\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[letterpaper,margin=1.03in]{geometry}
\usepackage{graphicx,xcolor}
\usepackage[hidelinks]{hyperref}
\definecolor{ink}{HTML}{183542}
\definecolor{teal}{HTML}{146B6B}

\makeatletter
\newcommand{\fixedplate}[3]{\par\addvspace{10pt}\noindent
\begin{minipage}{\linewidth}\centering\def\@captype{figure}
\includegraphics[width=\linewidth]{art/#1.pdf}\par\vspace{1pt}
\caption{#2}\label{#3}\end{minipage}\par\addvspace{10pt}}
\long\def\@makecaption#1#2{\vskip 5pt\begingroup\small\noindent
  {\sffamily\bfseries\color{teal}#1.}\enspace #2\par\endgroup}
\makeatother
\pdfinfoomitdate=1\pdftrailerid{}\pdfsuppressptexinfo=15
\hypersetup{pdftitle={Bell win frequencies with a fixed quantum memory},pdfauthor={Mark Gladden - Astra models}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Exp}{\mathbb E}

\newcommand{\sep}{\mathrm{SEP}}

\newcommand{\dist}{d_{\mathrm{tr}}}
\title{Bell win frequencies with a fixed quantum memory}
\author{Mark Gladden - Astra models\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\begin{center}
{\LARGE\bfseries\color{ink}Bell win frequencies with a fixed quantum memory\par}
\vspace{8pt}
{\large Mark Gladden - Astra models\par}
\vspace{2pt}{\small EQP.ai research laboratory\par}
\end{center}
\begin{abstract}
A quantum memory can help win a Bell game even when the source and memory marginals are separable and the memory marginal is returned exactly. Can this advantage persist? Consider one consistent stream with a fixed normal memory on a bipartite tensor-product space. Assume every unassisted source prefix is finite-dimensional and Bell-local under collective measurements. In a single causal experiment without communication, with i.i.d. question pairs independent of the resource, the upper limiting win frequency is almost surely at most the classical value. The memory may initially be correlated with the source and need not be returned. The proof compares a finite-rank truncation to the original source marginal and applies classical threshold repetition. Separately, consider a finite-dimensional source independent of a normal catalyst. If the joint catalyst returns exactly on average under the actual, full-support setting distribution, any activated nonlocal behavior implies that some finite tensor power of the source violates a Bell inequality. That inequality need not be the original one.
\end{abstract}

\section{Two uses of a memory}
Suppose Alice's memory qubit is half of a Bell pair, while the other half
arrives in Bob's source. Alice and Bob can play the CHSH game with this pair,
then Alice can replace her measured qubit by a maximally mixed one. The
source alone was a product across laboratories, the memory alone was useless
for CHSH, and its density matrix is restored, even conditioned on the
record. Yet the initial cross-correlation that made the win possible is
gone. If the referee keeps asking questions, how often can a fixed memory
supply such an advantage?

Our first result concerns one stream of source systems. Their joint state
need not be a product over time. We ask for locality of each entire
unassisted prefix, not merely of each arriving pair.
The finite-block comparison does not itself require causality; we need causality to talk about the same run at every time.
A second result concerns repeated independent copies of a state and a
catalyst initially independent of them. Both use the same comparison:
measure a second input with the \emph{same original source marginal} but
an independent separable memory. If the whole prefix is Bell-local, the
resulting comparison is local even when each party may use its full vector
of questions. Anup Rao's concentration theorem for this larger classical
game supplies the only repetition estimate we need~\cite{rao}.

Bavaresco et al.\ showed how to convert a finite-copy violation of a
Bell-local state into a nonlocal output state using local channels and an
initially independent catalyst. The full catalyst marginal is restored,
although it may be correlated with the output~\cite[Thm.~1]{bav}. Our second result runs in the opposite direction and
does not preserve the Bell scenario. For a mixture of $|00\rangle$ and
$|\psi^+\rangle=(|01\rangle+|10\rangle)/\sqrt{2}$, an earlier result
approximates the behavior on the original question and answer
alphabets even with small return error~\cite{w}. One party's entire
persistent memory has dimension at most three; the other can have any
finite dimension. Our converse does not imply this approximation. Karvonen's no-catalyst theorem for
wirings of behaviors~\cite{karv} uses different operations from joint
local measurements on source and memory states. For two-way distillable
sources, finite-copy Bell violation is already known without a catalytic
premise~\cite{bbds,zwc}.

\section{Games, source prefixes and memory}
Fix a two-player game with finite question sets $X,Y$, answer sets $A,B$,
joint question law $\mu$, and predicate $V(x,y,a,b)\in\{0,1\}$. Let
$v$ be its maximum winning probability over deterministic local responses
$a=f(x),b=h(y)$. Shared randomness does not increase this value. We take
$0<v<1$. There are $n$ independent draws from $\mu$; within one pair
the questions may be correlated. For a complete record put
\[
 Z_n=\frac{1}{n}\sum_{i=1}^n V(x_i,y_i,a_i,b_i),
 \qquad E_n(s)=\{Z_n>v+s\}.
\]

Write $S^n=S_A^nS_B^n$ for the finite-dimensional bipartite source
prefix and $C=C_A C_B$ for the initial bipartite memory. The memory
Hilbert space is $\mathcal H_{C_A}\otimes\mathcal H_{C_B}$, and all
states considered on it are normal, represented by positive trace-class
operators of trace one. Denote the initial joint state by $\xi_n$ and its
two marginals by $\sigma_n=\tr_C\xi_n$ and $\omega=\tr_{S^n}\xi_n$.
Bell locality of $\sigma_n$ means that every finite family of local POVMs
on $S_A^n:S_B^n$ has a local hidden-variable model independent of the
settings. The POVMs can be collective across copies.

The entire question sequence is independent of the joint initial resource,
including all random seeds. Apart from the source and memory, the only
resources are independent local preparations and shared classical randomness
independent of the quantum input. Any other initially correlated side
information belongs in the stated source or memory. The parties may use
normal local instruments and retain local histories and workspaces. There is no
communication, nonlocal postselection or later unaccounted shared
resource. Given their full setting vectors, a finite sequence of local
instruments composes into local POVMs with vector outcomes. In particular,
the comparison experiment on $\sigma_n\otimes\tau$ is local for every
separable memory $\tau$: for a product memory absorb its factors into
the local POVMs, then mix over product preparations. For trace-norm
limits of finite mixtures the claim follows from continuity and closedness
of the finite local polytope.

\begin{theorem}[Sustained win frequency]\label{thm:as}
Suppose the $\xi_n$ form one consistent family, meaning that tracing the
later source systems out of $\xi_m$ gives $\xi_n$ for $m\ge n$.
Their memory marginal is one fixed normal $\omega$. Assume that every
$\sigma_n$ is Bell-local. In one causal local experiment as above, in
which the round-$i$ operations access only the available source systems,
local memories, questions and histories, the actual record law satisfies
\[
                 \Prob\!\left\{\limsup_{n\to\infty}Z_n\le v\right\}=1 .
\]
No memory return and no initial independence of memory and source are
required.
\end{theorem}
We first prove a bound for a single block. The same cutoff on the
\emph{initial} memory will then work for every prefix, which is what lets
us pass to an event on infinite records.

\section{A finite-block bound with the original source as reference}
We use the following consequence of Rao's threshold repetition theorem
\cite[Thm.~7 and Sect.~8]{rao}. For the fixed game there exists $a_G>0$
such that every parallel local record law $Q$ obeys
\begin{equation}
 Q(E_n(s))\le \min\{1,2\exp(-a_Gns^3)\},\qquad 0<s<1-v .
 \label{eq:rao}
\end{equation}
For example, the bound in terms of an answer length
$c\ge\max\{1,\lceil\log_2(|A||B|)\rceil\}$ has the form
$2(1-s/[2(v+3s/4)])^{\alpha s^2 n/(c-\log_2(v+s/4))}$ for a
universal positive constant $\alpha$. Using $1-z\le e^{-z}$,
$v+3s/4\le1$ and $c-\log_2(v+s/4)\le c-\log_2 v$, one can take
$a_G=\alpha/[2(c-\log_2 v)]$. This constant need not be known
numerically. No projection-game restriction is needed. We neither
assume independent answers nor prove the underlying repetition theorem.
For instance, the two-copy classical CHSH all-win probability is $5/8$,
larger than $(3/4)^2$ \cite[Sect.~4]{ahq} (Fig.~\ref{fig:aggregate}). A bound for strategies that answer each classical
question immediately would not cover the aggregate local polytope.

\fixedplate{aggregate_CHSH}{Classical parallel CHSH with uniform questions. Rows and columns give a full two-bit question word and that party's answer word. A 1 means both games are won. For each of the 256 possible Alice maps, Bob's answer is optimized separately at each of his four question words. The best score is $10/16$.}{fig:aggregate}

The following dimension bound with the actual source marginal is the
operator form of Berta, Christandl and Renner's conditional min-entropy
bound~\cite[App.~B, Lem.~B.6 and proof of Lem.~B.9]{bcr}. We include
its short proof to identify the reference state used below.
\begin{lemma}[Finite memory domination]\label{lem:dim}
For a joint state $\zeta$ of a finite source $S$ and a memory of
dimension $d$, writing $\zeta_S=\tr_C\zeta$ gives
\[
 \zeta\le d\,\zeta_S\otimes I_C
       =d^2\,\zeta_S\otimes(I_C/d).
\]
\end{lemma}
\begin{proof}
For a unit vector with Schmidt expansion
$\psi=\sum_{j=1}^k\sqrt{\lambda_j}\,u_j\otimes w_j$ across $S:C$,
applying the support inverse square root of $\psi_S\otimes I_C$ gives
$\sum_j u_j\otimes w_j$ of squared norm $k\le d$. Its rank-one
operator is bounded above by $kI$. Conjugate back and take a convex
combination of pure-state inequalities for a mixed input.
\end{proof}
If $C$ is a finite tensor product, $I_C/d$ is itself a product state.
Taking the effect for the threshold event on both sides therefore bounds
the actual threshold probability by $2d^2\exp(-a_Gns^3)$ when $\sigma_n$
is Bell-local. Only the \emph{initial} memory is compared. There is no
factor $d^{2n}$. The positive-game comparison is due in this form to
Ara\'ujo, Hirsch and Quintino~\cite[Lem.~6]{ahq}: if a local state
contains the tested state with positive mixture weight, the game value
on the tested state is bounded by the classical value divided by that weight.

\begin{proposition}[Product cutoff]\label{prop:cut}
Let the source marginal of one block be Bell-local. For finite-rank local
projections $P_A,P_B$ of positive ranks $r_A,r_B$, set
\[
 \Pi=P_A\otimes P_B,\qquad r=r_A r_B,\qquad p=\tr(\Pi\omega)>0 .
\]
Then the actual record law $P$ satisfies
\begin{equation}
 P(E_n(s))\le \min\left\{1,\sqrt{1-p}+\frac{2r^2}{p}e^{-a_Gns^3}\right\}.
 \label{eq:cut}
\end{equation}
The bound is uniform over all joint extensions having this memory
marginal and Bell-local source marginal.
\end{proposition}
\begin{proof}
With identity operators on the source suppressed, let
$\widetilde\xi_n=\Pi\xi_n\Pi/p$. The projected purification,
normalized on success, has overlap $\sqrt p$ with the original
purification. Contractivity under partial trace yields
$\dist(\widetilde\xi_n,\xi_n)\le\sqrt{1-p}$, where
$\dist(\alpha,\beta)=\|\alpha-\beta\|_1/2$.
In the reduction onto the source the two off-diagonal blocks between
$\Pi$ and $I-\Pi$ disappear. Both diagonal reductions are positive, so
$p\widetilde\xi_{n,S^n}\le\sigma_n$. In particular there is no need to
assert that the conditioned source is Bell-local. Applying
Lemma~\ref{lem:dim} on the retained support yields
\begin{equation}
 \widetilde\xi_n\le r\widetilde\xi_{n,S^n}\otimes\Pi
 \le \frac{r^2}{p}\,\sigma_n\otimes\tau_\Pi,
 \qquad \tau_\Pi=\frac{P_A}{r_A}\otimes\frac{P_B}{r_B}.
 \label{eq:anchor}
\end{equation}
The right-hand reference is normalized apart from its displayed factor,
and its record law $Q$ is local. Positivity bounds the projected record
probability by $(r^2/p)Q(E_n(s))$. The record laws before and after
projection differ in total variation by at most $\sqrt{1-p}$. Combining
these estimates with~\eqref{eq:rao} proves~\eqref{eq:cut}.
\end{proof}

Normality supplies product cutoffs of arbitrarily high mass. Choose
finite local projections capturing all but $\varepsilon/2$ of each
reduced memory state. Then
$I-P_A\otimes P_B\le (I-P_A)\otimes I+I\otimes(I-P_B)$ shows
$1-p\le\varepsilon$. No entropy or mean-energy bound is used. One-sided
control is not sufficient for arbitrary initial correlations: the useful
entanglement could be entirely between one party's source and the
opposite memory. Projection here is a comparison of initial states, not
an allowed postselection step in a Bell test.

\begin{proof}[Proof of Theorem~\ref{thm:as}]
\textit{Summability under one projected law.}
Fix a product cutoff with $p>0$ \emph{before} taking any limit in $n$.
The family $\widetilde\xi_n$ remains consistent because the projection
acts on the same initial memory and $p$ is independent of $n$.
Because the same instruments process each prefix, summing the later
outcomes of a longer causal run recovers the shorter run: later
nonselective instruments are trace-preserving, and future questions
are fresh. The finite-alphabet record laws thus extend to one process,
with law $P^\Pi$. By
\eqref{eq:anchor} its threshold probabilities are bounded by
$(2r^2/p)e^{-a_Gns^3}$. For each fixed $s\in(0,1-v)$ these probabilities
are summable, so Borel--Cantelli excludes infinitely many crossings.
Intersecting over rational $s$ shows that the bad event
$H=\{\limsup_n Z_n>v\}$ has $P^\Pi(H)=0$.

\noindent\textit{Transfer to the actual record law.}
For any event measurable up to a finite time, the difference of its
probabilities under $P$ and $P^\Pi$ is at most $\sqrt{1-p}$ by the same
initial trace-distance estimate. Every event in the record sigma-algebra
is approximable in the finite measure $P+P^\Pi$ by events in the algebra
of finite prefixes. Indeed the sets approximable in symmetric-difference
measure contain that algebra and are closed under complements and finite
unions. A countable union is approximated by a finite subunion using
continuity from below, so the approximable sets form a sigma-algebra. Consequently the
same total-variation bound holds on infinite records. In particular,
$P(H)\le\sqrt{1-p}$, and product cutoffs with $p\to1$ give $P(H)=0$.
\end{proof}
The additive error in~\eqref{eq:cut} is \emph{not} summable for a fixed
nontrivial cutoff. It is the projected law, not the original bound with
that error term, to which we applied Borel--Cantelli. Unrelated
$n$-dependent experiments have a block bound, but no common sample path
on which to assert the almost-sure conclusion.

\section{Which correlations pay for the advantage?}
For a single block write $S=S^n$, $\xi=\xi_n$, $\sigma=\sigma_n$
and $\delta=\Exp_P Z_n-v$. Consider the normalized, trace-distance
smoothed quantity
\[
 B_\sigma^\eta(\xi)=
 \inf_{\substack{\xi'\ \mathrm{state},\;\dist(\xi',\xi)\le\eta\\
                   \tau\in\sep(C_A:C_B)}}
             D(\xi'\|\sigma\otimes\tau),\qquad 0\le\eta<1 .
\]
Here $D$ is quantum relative entropy with natural logarithms and its
usual infinite value when supports are incompatible. The source in the
reference is always $\sigma$, not the source marginal of $\xi'$.

\begin{proposition}[Correlation budget]\label{prop:budget}
On a Bell-local source block,
\begin{equation}
 \frac{a_Gn}{2}(\delta-\eta)_+^3\le B_\sigma^\eta(\xi)+\ln 3.
 \label{eq:entropy}
\end{equation}
In finite dimension at $\eta=0$,
$B_\sigma^0(\xi)=I(S:C)_\xi+E_R(\omega)$,
where $E_R(\omega)=\inf_{\tau\in\sep}D(\omega\|\tau)$.
\end{proposition}
\begin{proof}
For the record law $Q$ on $\sigma\otimes\tau$, put
$Y=a_Gn(Z_n-v)_+^3$. Equation~\eqref{eq:rao} gives
$Q(Y>t)\le 2e^{-t}$ for $t>0$ (the event is empty beyond the maximum).
Integration of this tail gives
\[
 \Exp_Q e^{Y/2}
 =1+\tfrac12\int_0^\infty e^{t/2}Q(Y>t)\,dt\le3 .
\]
Write $P'$ for the record law on $\xi'$. Exponentially tilting $Q$
by $Y/2$ and using nonnegativity of relative entropy gives
$D(P'\|Q)\ge\Exp_{P'}Y/2-\ln 3$. The mean score differs from the
original one by at most $\eta$ because scores lie in $[0,1]$.
Jensen's inequality for $z\mapsto(z-v)_+^3$, followed by data
processing on the common measurement, now proves~\eqref{eq:entropy}
after taking infima. For the finite-dimensional identity expand the
logarithms on their supports:
\[
 D(\xi\|\sigma\otimes\tau)
 = D(\xi\|\sigma\otimes\omega)+D(\omega\|\tau).
\]
The first term is $I(S:C)_\xi$. This identity has not been used to
subtract possibly infinite entropies in the normal-memory proof.
\end{proof}
Arnon-Friedman and Yuen~\cite[Thm.~1]{ay} already derive an extensive
lower bound on the entanglement of formation of the \emph{whole} state
from constant success in a repeated threshold game. Horodecki and
Murta~\cite[Thm.~2]{hm} bound asymptotic relative entropy of
nonlocality by relative entropy of entanglement of the whole state.
Here an entangled
Bell-local source is retained in the reference: the charge is on
source--memory correlations and the memory itself, not on total
entanglement across the laboratories. For fixed positive mean advantage,
this combined finite-dimensional cost grows at least linearly in $n$. For a memory of
dimension $d$, Lemma~\ref{lem:dim} bounds the cost by $2\ln d$ using
$\tau=I_C/d$ and monotonicity of the logarithm on supports. Thus a fixed
mean gap on increasing Bell-local blocks requires exponentially growing
memory dimension. The coefficient concerns a state comparison, not an
optimal CHSH probability bound. More generally
\eqref{eq:anchor} gives
$B_\sigma^{\sqrt{1-p}}(\xi)\le2\ln r-\ln p$ without requiring the
unsmoothed cost to be finite.

For comparison, suppose the memory is classical in $m$ occupied
orthogonal local product flags, so
$\xi=\sum_j p_j\sigma_j\otimes|f_j\rangle\langle f_j|$ with
$\sum_j p_j\sigma_j=\sigma$. The uniform mixture $\tau_f$ of these
flags is separable. Since $p_j\sigma_j\le\sigma$ on each flag block,
$\xi\le m\,\sigma\otimes\tau_f$: the threshold prefactor from this
comparison is $m$, rather than $d^2$. This argument requires neither
locality of the individual $\sigma_j$ nor a conditional hidden-variable
model for the flagged states. It also illustrates why smoothing with
the new source marginal can be misleading: selection of one flag can
reveal a nonlocal component of a Bell-local mixture.

\paragraph{One-shot CHSH with conditional return.}
In the opening example $S_A$ and $C_B$ can be trivial. The pure state on
$C_A S_B$ has vector $|\Phi\rangle=(|00\rangle+|11\rangle)/\sqrt2$. Use $Z,X$ for
Alice and $(Z+X)/\sqrt2,(Z-X)/\sqrt2$ for Bob. The four correlators
in CHSH order are $(1,1,1,-1)/\sqrt2$, so the game with uniform
questions is won with probability $(2+\sqrt2)/4>3/4$. Alice's
instrument measures and then prepares $I/2$ independently of its outcome,
so even the conditioned memory state has returned (Fig.~\ref{fig:reset}). For $n$ independent
such pairs, $\sigma_n$ is product across the laboratories, $d=2^n$,
$E_R(\omega)=0$ and $I(S^n:C)=2n\ln 2$. Resetting the used qubits gives
the same per-round win probability. This is a family of \emph{growing}
memories. It attains $B^0_{\sigma_n}=2\ln d$, not equality in the game tail bound. Thus
return alone cannot enforce a one-shot converse when inputs are initially
correlated. Swapping the laboratories makes Alice's memory trivial
without changing this control.

\fixedplate{correlated_reset}{CHSH with a Bell pair split between Alice's memory and Bob's source. For each setting pair, the two winning outcomes have probability $(1+1/\sqrt2)/4$ each, and the other two have probability $(1-1/\sqrt2)/4$ each. Alice resets the memory even on a losing outcome. Its marginal returns; its original correlation with the source does not.}{fig:reset}

\section{Exact return with an independent normal catalyst}
The stream theorem allows correlations in the initial input and needs no memory return. Here, instead, the catalyst starts independent of the source and its entire joint marginal must return exactly on average under the actual, full-support setting distribution. The conclusion is the existence of \emph{some} finite-copy Bell witness, not necessarily in the original scenario.

In entanglement distillation, Masajada, Philip and Streltsov compare
fidelity with an independent finite-dimensional auxiliary state to
unassisted fidelity using its max-relative entropy of entanglement;
they also reuse a returned catalyst on fresh inputs~\cite[Lems.~13--14]{mps}.
Their test is a distillation fidelity, not a Bell score. The related
state-conversion theorem of Ao, Philip and Streltsov~\cite[Thm.~1 and
Table~1]{aps} does not cover general local operations with shared
randomness.

Let $\rho_{AB}$ be a fixed finite-dimensional bipartite state. Local
instruments acting on $\rho\otimes\omega$ produce a finite behavior
$b(a,b'|x,y)$ and an updated catalyst. The independent initial catalyst
$\omega$ is a normal state on $C_A C_B$. Denote the outcome maps by
$\mathcal I_{a|x}$ and $\mathcal J_{b'|y}$, outputting the corresponding
local memory. For a fixed full-support actual setting law $\mu$,
the return assumption is
\begin{equation}
 T(\omega)=\omega,\qquad
 T(\zeta)=\sum_{x,y,a,b'}\mu(x,y)
 (\mathcal I_{a|x}\otimes\mathcal J_{b'|y})(\rho\otimes\zeta).
 \label{eq:return}
\end{equation}
A fresh independent shared-random mixture of product instruments can
likewise be averaged into this formula. It is the joint catalyst
marginal that returns, not just its two local reductions. This is the return convention of
\cite[App.~B, (c3)]{bav} when $\mu$ is a product law; here the two
questions in a round may be correlated.

\begin{theorem}[Independent-input converse]\label{thm:return}
If the behavior produced under~\eqref{eq:return} is nonlocal, there is
a finite $n$ for which $\rho^{\otimes n}$ violates some Bell inequality
under collective local measurements. The catalyst need not have finite
dimension or entropy. The conclusion asserts neither a violation in the
original Bell scenario nor a uniform copy bound.
\end{theorem}
\begin{proof}
\textit{A Boolean game with an advantage.} First suppose the behavior wins a finite Boolean game at rate
$w=v+\Delta$ with $\Delta>0$. Repeat the instruments, without adapting
them to earlier outcomes, using fresh independent copies of $\rho$ and
fresh question pairs. Ignoring previous records leaves the joint catalyst
in $T^j(\omega)=\omega$ before use $j+1$. The fresh source is independent
of this state. Every round thus has \emph{unconditional} mean $w$,
irrespective of correlations between the wins.
For $0<s<\Delta$ write $h=(\Delta-s)/(1-v-s)>0$. Since $Z_n\le1$
and $Z_n\le v+s$ off $E_n(s)$, its mean $w$ forces
$P(E_n(s))\ge h$ for every $n$.

Choose one initial product cutoff with $\sqrt{1-p}<h/2$. With this
cutoff fixed, positivity in~\eqref{eq:anchor} and trace-distance
contractivity show that running the apparatus on
$\rho^{\otimes n}\otimes\tau_\Pi$ produces a record law $Q_n$ with
\[
 Q_n(E_n(s))\ \ge\ \frac{p}{r^2}\bigl(h-\sqrt{1-p}\bigr).
\]
The order comparison itself did not need source locality. For large
enough finite $n$ this lower bound exceeds the classical threshold
bound~\eqref{eq:rao}. The experiment defining $Q_n$ uses just the
source copies and product ancillary states. Its threshold predicate is
scored on \emph{all} runs and hence is an ordinary Bell witness on
$\rho^{\otimes n}$.

\noindent\textit{From a finite Bell separator to a Boolean game.}
A nonlocal behavior need not violate any deterministic game on
its original settings and outcomes~\cite{faleiro}. Ara\'ujo, Hirsch and
Quintino give probabilistic-payoff conversion, threshold repetition for
probabilistic predicates, and an exact deterministic-game lift for two
outputs per party~\cite[Thms.~2--3 and Sect.~4.1, n.~5]{ahq}.
Faleiro et al.\ ask whether local processing can instead make a given
nonlocal behavior detectable by \emph{some} deterministic game
\cite[Discussion and App.~D]{faleiro}. For finite bipartite behaviors,
the question duplication below gives such a game. It neither detects
every behavior in its original scenario nor gives an exact lift of
every Bell functional. A separating linear functional exists
for the finite local polytope. Divide its coefficients by $\mu(x,y)>0$
and apply one global positive affine normalization to obtain a payoff
$g(x,y,a,b')\in[0,1]$ with local optimum $v_g$ and actual value
$v_g+\Delta_g$ for some $\Delta_g>0$.

Uniform Boolean rounding over label rectangles is known for weighted
graphs~\cite[Lem.~4.3]{bclsv}. Here we count the labeled Bell strategies
directly. Append independent private question labels $u,t$ uniform on
$\{1,\dots,M\}$ to the respective questions. The device ignores them,
so~\eqref{eq:return} is unchanged. Draw a fixed truth table with
independent entries $V(x,u,y,t,a,b')$ of respective Bernoulli means
$g(x,y,a,b')$. For any deterministic labeled strategy, its expected
value over the choice of this table is at most $v_g$, since averaging
the answers over independent labels supplies local stochastic responses
for $g$. Its value is a weighted sum of independent entries whose
squared weights sum to
$M^{-2}\sum_{x,y}\mu(x,y)^2\le M^{-2}$. The same upper bound on the
sum of squared weights holds for the fixed lifted quantum behavior,
since splitting a weight among its answer pairs cannot increase the
sum of squares.

Put $\varepsilon=\Delta_g/4$ and
$C_0=|X|\ln|A|+|Y|\ln|B|$. Hoeffding's inequality and a union bound
over the $\exp(MC_0)$ deterministic labeled strategies give failure
probability at most
\[
 \exp(MC_0-2\varepsilon^2M^2)+\exp(-2\varepsilon^2M^2)
\]
for the joint requirement that all classical scores are at most $v_g+\varepsilon$
and the lifted quantum score is at least $v_g+\Delta_g-\varepsilon$. This is
less than one for sufficiently large finite $M$: the strategy
count grows exponentially in $M$, but the deviation probability falls
exponentially in $M^2$. Fix one successful table \emph{once}, prior to
any trial. Its gap for the label-ignoring behavior is at least
$\Delta_g-2\varepsilon>0$. No fresh verifier coin is revealed to the devices.
Its classical value is less than one, and is positive because at least
one input/answer tuple of positive question probability is winning.
It supplies a Boolean game with positive advantage while preserving the
actual averaged return map. Apply the first part of the proof.
\end{proof}

\paragraph{Stationarity does not imply independent wins.}
For an elementary illustration of~\eqref{eq:return}, take fresh Bell pairs as sources. Independently draw one fair shared bit at the outset and keep it in two identical classical registers. On bit 0 the parties use the CHSH measurements above. On bit 1 they always output $(0,0)$. Neither operation changes the registers. Ignoring the outcome preserves the fair joint flag, but learning the outcome can update its distribution (Fig.~\ref{fig:flag}). Writing $q=(2+\sqrt2)/4$, successive win indicators have covariance $(q-3/4)^2/4>0$, since the trials are independent only after conditioning on the flag. The source in this illustration is already nonlocal; it does not exhibit activation of a local source.
\fixedplate{independent_return}{Joint catalyst probabilities in the basis $|00\rangle,|11\rangle$ for the independent-flag example (rounded). Conditioning on a win or loss changes the flag weights. Averaging those conditional states with their actual probabilities restores $(1/2,1/2)$. This return is weaker than the branch-by-branch reset of Fig.~\ref{fig:reset}.}{fig:flag}

The cutoff, the positive gap and the game all enter this existence
argument. Even when the original instrument violates CHSH, the returned
finite-copy witness can be a larger threshold test. No entangled
tensor-stable Bell-local state is constructed or ruled out. For the
stream theorem there is no independent-copy or return premise; for the
one-shot converse, initial independence is indispensable. Neither
statement addresses nonnormal states or general commuting-operator
models.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text.
Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}